\documentclass[11pt]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\Mt}{\widetilde M}
\newcommand{\Mcal}{\widetilde{\mathcal M}}
\newcommand{\Cv}{\vec C}

\title[The independence step in Shkredov's approach to Zaremba's conjecture]{A remark on the independence step in Shkredov's approach to Zaremba's conjecture}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{20 November 2026}

\begin{document}

\begin{abstract}
The proof of Proposition~35 in Shkredov's preprint \cite{Shk} applies a repulsion inequality (Corollary~34) to three denominators $x,y,z$, which must be $\Cv$-independent for the vector $\Cv$ of formula~(116) of \cite{Shk}. We show that, in the situation of that proof, this independence cannot hold: the identity~(75) of \cite{Shk}, $d(y,z)x+d(z,x)y+d(x,y)z=0$, is a nonzero integer relation whose coefficients lie in the box defined by $\Cv$ as soon as two of the three inequalities needed for the contradiction in that proof are satisfied. The same holds for the triple $(x,y_0,z)$ to which Lemma~32 of \cite{Shk} is applied. We also record that the deduction drawn from Proposition~35 in \S5.2 of \cite{Shk} does not address the second alternative of that proposition. These remarks concern the proofs only: they do not contradict the statements of the theorems of \cite{Shk}, nor of \cite{Zh}, whose \S4 follows the same framework. Nothing in this note has been checked by a professional mathematician or by any third party.
\end{abstract}

\maketitle

\section{Setting}

We use the notation of \cite{Shk} (version~2). Let $q$ be large, $t=q^{1/2-\varepsilon}$, $N=q/t^2$ and $H=N^{9/20}$. If an integer $w=K(r_1,\dots,r_s)$ is the denominator of a convergent of a fraction, write $\widehat w=K(r_2,\dots,r_s)$ for the corresponding numerator, and put
\[
 d(x,y)=x\,\widehat y-y\,\widehat x \qquad\text{\cite[(70)]{Shk}}.
\]
For all such $x,y,z$ one has the identity
\begin{equation}\label{eq:75}
 d(y,z)\,x+d(z,x)\,y+d(x,y)\,z=0 \qquad\text{\cite[(75)]{Shk}}.
\end{equation}
By \cite[Definition~24]{Shk}, elements $x_1,x_2,x_3$ of $\mathbb Z/q\mathbb Z$ are \emph{$\Cv$-independent} if $\sum\alpha_jx_j\equiv0\pmod q$ with integers $|\alpha_j|\le C_j$ forces $\alpha_1=\alpha_2=\alpha_3=0$. A relation $\sum\alpha_jx_j=0$ in $\mathbb Z$ is in particular such a congruence. The conclusion of \cite[Lemma~32]{Shk} is stated for equations $\alpha x+\beta y+\gamma z=0$ in integers.

\smallskip
\noindent\textbf{The step in question.} In the proof of \cite[Proposition~35]{Shk} one has points $a<b<c$ of an interval $I$, with $I_*=c-a\le|I|$, and the following integers:
\begin{itemize}
\item $x=q_s(a)$, a convergent denominator of $a/q$;
\item $y_0=y_0(b)$ and $z=z(c)$, distinct $\Mt$-critical denominators of $b/q$ and $c/q$ supplied by \cite[Lemma~32]{Shk}, with $\max\{y_0,z\}\in[tH,\sqrt q]$; the proof treats the case $\max\{y_0,z\}=y_0$;
\item $y\ge y_0$, a convergent denominator $y=y_n(b)\le\sqrt q$ of $b/q$ with $c_{n+1}(b)\,y>\sqrt q$, and the number $\Mcal\le c_{n+1}(b)$ defined by $\Mcal y=\sqrt q$.
\end{itemize}
Thus $z<y_0\le y$. The bounds (121)--(122) of \cite{Shk} are obtained through the numerators $\widehat x,\widehat y,\widehat z$ of these convergents and read
\begin{equation}\label{eq:res}
 |bx-q\widehat x|\le X_1:=2I_*x,\qquad |by-q\widehat y|\le X_2:=\frac{q}{\Mcal y}=\sqrt q,\qquad |bz-q\widehat z|\le X_3:=2I_*z .
\end{equation}
The vector $\Cv$ is the one given by \cite[(116)]{Shk} with $k=3$:
\[
 C_1=2\Big(\frac{12X_2X_3}{tX_1}\Big)^{1/2},\qquad C_2=2\Big(\frac{12X_1X_3}{tX_2}\Big)^{1/2},\qquad C_3=2\Big(\frac{12X_1X_2}{tX_3}\Big)^{1/2}.
\]
The second part of Corollary~34 of \cite{Shk} is applied in (123) to $(x,y,z)$ and the point $b$, with this $\Cv$; its hypothesis includes the $\Cv$-independence of $(x,y,z)$. It yields $C_1x+C_2y+C_3z\ge q/(4Mt)$, and the proof obtains a contradiction by establishing
\begin{equation}\label{eq:contr}
 C_1x<\frac{q}{12Mt},\qquad C_2y<\frac{q}{12Mt},\qquad C_3z<\frac{q}{12Mt}
\end{equation}
through its inequalities (124)--(127). With \eqref{eq:res} one computes
\begin{equation}\label{eq:C}
 C_1^2=\frac{48\sqrt q\,z}{t\,x},\qquad C_2^2=\frac{192\,I_*^2\,x\,z}{t\sqrt q},\qquad C_3^2=\frac{48\sqrt q\,x}{t\,z},
\end{equation}
so that the first two inequalities of \eqref{eq:contr} are equivalent to
\begin{equation}\label{eq:req}
 t\,x\,z<\frac{q^{3/2}}{6912\,M^2}\qquad\text{and}\qquad I_*^2\,x\,y^2\,z\,t<\frac{q^{5/2}}{27648\,M^2}.
\end{equation}

\section{The obstruction}

\begin{lemma}\label{lem:id}
Let $b,q$ be integers and let $x,y$ be convergent denominators with numerators $\widehat x,\widehat y$. Then
\[
 q\,d(x,y)=y\,(bx-q\widehat x)-x\,(by-q\widehat y),\qquad\text{hence}\qquad
 |d(x,y)|\le\frac{x\,|by-q\widehat y|+y\,|bx-q\widehat x|}{q}.
\]
\end{lemma}

\begin{proof}
The terms in $b$ cancel, and what remains is $q(x\widehat y-y\widehat x)$.
\end{proof}

\begin{proposition}\label{prop:main}
Let $x,y,z$ be convergent denominators with $y\ne z$, let $M\ge1$, and assume \eqref{eq:res} and the first two inequalities of \eqref{eq:contr}. Put
\[
 (\alpha,\beta,\gamma)=\bigl(d(y,z),\,d(z,x),\,d(x,y)\bigr).
\]
Then $(\alpha,\beta,\gamma)$ is a nonzero vector of integers with $\alpha x+\beta y+\gamma z=0$, and
\[
 |\alpha|\le C_1,\qquad |\beta|\le C_2,\qquad |\gamma|\le C_3 .
\]
In particular $(x,y,z)$ is not $\Cv$-independent, and Corollary~34 of \cite{Shk} does not apply to it.
\end{proposition}

\begin{proof}
The relation is \eqref{eq:75}. If $\alpha=d(y,z)=0$, then $\widehat y/y=\widehat z/z$ with both fractions in lowest terms, so $y=z$, which is excluded; hence $\alpha\neq 0$. By Lemma~\ref{lem:id} and \eqref{eq:res},
\[
 |\alpha|\le\frac{z(\sqrt q+2I_*y)}{q},\qquad |\beta|\le\frac{4I_*xz}{q},\qquad |\gamma|\le\frac{x(\sqrt q+2I_*y)}{q}.
\]
Comparing squares with \eqref{eq:C}:
\begin{itemize}
\item the bound for $|\beta|$ is at most $C_2$ if and only if $txz\le12\,q^{3/2}$;
\item the bounds for $|\alpha|$ and $|\gamma|$ are at most $C_1$ and $C_3$ respectively if and only if $txz(\sqrt q+2I_*y)^2\le48\,q^{5/2}$.
\end{itemize}
The first condition follows from the first inequality of \eqref{eq:req}. For the second, $(\sqrt q+2I_*y)^2\le2q+8I_*^2y^2$, so \eqref{eq:req} gives
\[
 txz(\sqrt q+2I_*y)^2<\frac{2\,q^{5/2}}{6912\,M^2}+\frac{8\,q^{5/2}}{27648\,M^2}<q^{5/2}.\qedhere
\]
\end{proof}

Proposition~\ref{prop:main} uses nothing beyond the bounds \eqref{eq:res} and two of the inequalities \eqref{eq:contr} that the proof of \cite[Proposition~35]{Shk} needs for its contradiction. Hence, whenever that contradiction is available, the hypothesis of Corollary~34 fails for $(x,y,z)$.

\begin{proposition}\label{prop:y0}
In the setting of Section~1, assume moreover $z<y_0\le y$, $y_0\ge tH$, $x\le H\sqrt q$, $\Mt\ge1$ and $|by_0-q\widehat y_0|\le q/(\Mt y_0)$. Then
\[
 (\alpha_0,\beta,\gamma_0)=\bigl(d(y_0,z),\,d(z,x),\,d(x,y_0)\bigr)
\]
is a nonzero vector of integers with $\alpha_0x+\beta y_0+\gamma_0z=0$ and $|\alpha_0|\le C_1$, $|\beta|\le C_2$, $|\gamma_0|\le C_3$, for the same vector $\Cv$.
\end{proposition}

\begin{proof}
As before $\alpha_0\ne0$ since $y_0\ne z$, and the bound for $\beta$ is unchanged. By Lemma~\ref{lem:id},
\[
 |\alpha_0|\le\frac{2I_*y_0z}{q}+\frac{z}{\Mt y_0},\qquad |\gamma_0|\le\frac{2I_*y_0x}{q}+\frac{x}{\Mt y_0}.
\]
In each bound the first term is at most $C_1/2$, respectively $C_3/2$, if and only if $I_*^2\,x\,y_0^2\,z\,t\le3\,q^{5/2}$, which follows from \eqref{eq:req} and $y_0\le y$. The second term is at most $C_1/2$, respectively $C_3/2$, if and only if $x\,z\,t\le12\,\Mt^2y_0^2\sqrt q$, and indeed $x\,z\,t\le H\sqrt q\cdot y_0\cdot t\le\sqrt q\,y_0^2$.
\end{proof}

\begin{remark}
In \cite{Shk} the hypotheses of Proposition~\ref{prop:y0} come from the statement of Lemma~32 ($y_0=\max\{y_0,z\}\ge tH$, and $y_0$ is $\Mt$-critical) and from the range of $x$: the critical denominators of $a$ considered there are at most $T=\sqrt q\,N^{2/7}$, and $x=q_s(a)$ lies at most $m^2$ steps beyond them with partial quotients bounded by $M_*\le N^{10^{-10}}$, so that $x\le H\sqrt q$ for large $q$. Thus the conclusion of Lemma~32, in the form in which it is used in the proof of Proposition~35, cannot hold in this range of parameters.

The remark following (77) in \cite{Shk} anticipates small relations coming from \eqref{eq:75} when $a,b,c$ are close, and the points are separated for this reason. Propositions~\ref{prop:main} and~\ref{prop:y0} show that this separation does not suffice here: the coefficients of \eqref{eq:75} are controlled by the residues modulo $q$ at the single point $b$, and the inequalities that produce the contradiction are those that place the coefficients in the box.
\end{remark}

\section{The deduction drawn from Proposition~35}

Proposition~35 of \cite{Shk} concludes with an alternative: either $I$ does not satisfy the $\delta$-Assumption, or some $a\in I\cap Z_M^{-1}(t)$ has a large partial quotient (at least $M_*$) at a denominator in $[\sqrt{qN}/H,\sqrt{qN}]$. In \S5.2, Proposition~35 is invoked to conclude that subintervals of the relevant length ``cannot satisfy $\delta$-Assumption''. This requires the second alternative to fail for every $a\in I\cap Z_M^{-1}(t)$. The sentence preceding the deduction gives, for points of $Z_*\cap Z_*^{-1}$, an upper bound on the denominators $x(a)$; it does not treat the partial quotients of the points of $I\cap Z_M^{-1}(t)$ at denominators in $[\sqrt{qN}/H,\sqrt{qN}]$. The text before Proposition~35 remarks that one should work with the smaller set $(Z_M(t)\cap Z_{M_*}(tH))\cap(Z_M(t)\cap Z_{M_*}(tH))^{-1}$; we did not find this restriction carried out in the statement or proof of Proposition~35, nor an argument excluding the second alternative in \S5.2. We record this as a point that we could not complete from the text, independently of Section~2.

\section{Scope}

\begin{enumerate}
\item Section~2 is a statement about the proof of \cite[Proposition~35]{Shk} as written in version~2: the triples to which Lemma~32 and Corollary~34 are applied there carry the relation \eqref{eq:75} with coefficients in the box of $\Cv$. The results of \cite{Shk} whose proofs pass through Proposition~35 (\S5.2, and \S5.4 which uses its conclusion) depend on a replacement for this step.
\item The introduction of \cite{Zh} states that its \S4 outlines Shkredov's argument and that its expansion theorem is implemented in the framework of the proof of Theorem~8 of \cite{Shk}. To that extent Theorem~1.2 of \cite{Zh} depends on the same step. We have not examined \cite{Zh} beyond this.
\item These remarks do not contradict the statements of the theorems of \cite{Shk} or \cite{Zh}. Results that do not use this step, such as the bound $M=O(\log q/\log\log q)$ of \cite{MMS}, are not concerned.
\item Status. Lemma~\ref{lem:id} and Propositions~\ref{prop:main} and~\ref{prop:y0} are proved above. Their application to \cite{Shk} rests on our reading of formulas (70), (75), (116), (121)--(127), of Definition~24, Lemma~32 and Corollary~34 of that paper.
\item \textbf{No external check.} Nothing in this note has been checked by a professional mathematician or by any third party: neither the proofs, nor the reading of \cite{Shk}, nor the ancillary script. The only checks are those carried out by the author with the AI model named below.
\end{enumerate}

\section*{Ancillary file}
\texttt{anc/cramer\_identity.py} checks in exact integer arithmetic: Lemma~\ref{lem:id} and identity~\eqref{eq:75} on convergents of random fractions (2993 configurations with $q=10^{12}+39$); and the inequalities $|\alpha|\le C_1$, $|\beta|\le C_2$, $|\gamma|\le C_3$ of Proposition~\ref{prop:main} on 5000 random parameter sets satisfying \eqref{eq:req}, together with those of Proposition~\ref{prop:y0} on the 4957 of these sets that satisfy $xzt\le\sqrt q\,y_0^2$. Its output is in \texttt{anc/cramer\_identity\_output.log}. These checks support the algebra; they are not part of the proofs.

\section*{Use of AI}
This note was prepared with the assistance of an AI model (Claude, Anthropic), which carried out the reading of \cite{Shk}, the computations and the drafting under the author's direction. The author takes responsibility for the content.


\begin{thebibliography}{9}
\bibitem{Shk} I.~D.~Shkredov, \emph{On some results of Korobov and Larcher and Zaremba's conjecture}, arXiv:2603.14116v2 (24 June 2026).
\bibitem{Zh} X.~Zhang, \emph{Expansion in $\mathrm{SL}_2(\mathbb Z/q\mathbb Z)$ and Zaremba's conjecture}, arXiv:2605.02518v2 (8 May 2026).
\bibitem{MMS} N.~G.~Moshchevitin, B.~Murphy, I.~D.~Shkredov, \emph{On Korobov bound concerning Zaremba's conjecture}, arXiv:2212.14646.
\end{thebibliography}
\end{document}